\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Hamiltonian circuits in the tope graphs of alternating arrangements},
  pdfauthor={Peter Graham}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}
\newcommand{\inv}{\text{\oe}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cell}[2]{\fill (#1,-#2) rectangle ++(1,-1);}

\title{Hamiltonian circuits in the tope graphs of alternating arrangements}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We show that the tope graph of an alternating arrangement of $n$ hyperplanes in $\R^d$, with
$n,d\ge2$, has a Hamiltonian circuit if and only if its odd-even invariant is zero. The graph joins two
regions when they share a facet, and the invariant is the absolute difference between the numbers of
regions with an even and with an odd number of minus signs in their sign vectors.
The invariant, determined by Lawrence for $d\le n$, is
nonzero exactly when $n$ is even, $d$ is odd and $d\le n$. For $2\le d\le n$ our result says that the words of
length $n$ in two letters in which at most $k=d-1$ pairs of neighboring letters differ can be listed
cyclically, flipping one letter at each step, if and only if $n$ or $k$ is odd. The result answers a
question of Kemper and Lawrence, who proved the cases $d=3$ and $d=n-1$ for odd $n$. The proof is an
induction on odd lengths that adds two letters at a time, followed by one step to even length.
Both statements are checked in Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization
and text were produced by AI models from OpenAI and Anthropic, working under
the author's direction.
\end{abstract}
\medskip


\section{Introduction}

Fix real numbers $\alpha_1<\dots<\alpha_n$. A real polynomial of degree less than $d$ that
vanishes at none of them has a pattern of $n$ signs. Can all the patterns that occur be listed
in a circle, each once, so that neighboring patterns differ in one sign? Each step flips one sign,
so such a list has as many patterns with an even number of minus signs as with an odd number. Kemper and
Lawrence \cite{KL} asked in 2016 whether this is the only obstruction. We show that it is: for $n,d\ge2$
the list exists except when $n$ is even, $d$ is odd
and $d\le n$.

In geometric terms, the polynomials form the space $\R^d$ of their coefficients, and those
vanishing at $\alpha_i$ form a hyperplane $H_i$ through the origin. The $H_i$ make up an \emph{alternating
arrangement}. A point of $\R^d$ on none of them has a \emph{sign vector}, the pattern of signs of
its polynomial. The \emph{tope graph} of the arrangement has as its vertices the sign vectors that
occur, two being adjacent when they differ in exactly one sign, so the circular lists are its
Hamiltonian circuits. The \emph{odd-even invariant} $\inv$, introduced by
Lawrence \cite{L}, is the absolute value of the difference between the numbers of these vectors
with an even and with an odd number of minus signs. As noted, a Hamiltonian circuit forces $\inv=0$
\cite[Theorem~1]{KL}.

The sign vectors correspond to the regions, called \emph{topes}, into which the hyperplanes cut the space,
and are adjacent when their regions share a facet. Up to combinatorial type every
alternating arrangement arises as above, and the type depends only on $n$ and $d$ \cite[Section~3]{KL}.
Section~\ref{sec:lean} compares the definitions.

The converse, that $\inv=0$ gives a Hamiltonian circuit, fails for infinitely many arrangements of
hyperplanes through the origin, as Kemper and Lawrence \cite{KL} showed, prompted by a question of Reiner.
For $n=d$, they noted,
all sign vectors occur, the graph is that of the $n$-cube, and a circuit is a cyclic Gray code. They found
circuits for odd $n$ when $d=3$ or $d=n-1$, and wrote that these results and ``some small
examples'' lead to ``a very natural question'' \cite[Section~6, Question~4]{KL}:
\begin{quote}
Is it true that the tope graph of an alternating arrangement $\mathcal A$ of $n$ hyperplanes in
$\R^d$ has a Hamiltonian circuit if and only if $\inv(\mathcal A)=0$?
\end{quote}
Theorem~\ref{thm:main} answers it for all $n,d\ge2$.

\begin{theorem}\label{thm:main}
Let $n,d\ge2$. The tope graph of an alternating arrangement of $n$ hyperplanes in $\R^d$ has a
Hamiltonian circuit if and only if its odd-even invariant is zero. This is the case if and only
if $n<d$, or $n$ is odd, or $d$ is even.
\end{theorem}

For $d\le n$ the second sentence is a theorem of Lawrence \cite[Theorem~5]{L}. Circuits exist for
$d=2$ and for $n<d$, where they are immediate, and in the cases of \cite{KL} above. What we add is the
existence of the circuits in the remaining cases. They are built by an induction that lengthens the
patterns by two signs. The difficulty is to choose the circuits for different $d$ so that the steps
flipping the first sign match and the induction can continue. The complete proof is in Lean
(Section~\ref{sec:lean}); Section~\ref{sec:proof} outlines it.

A polynomial of degree less than $d$ changes sign at most $d-1$ times, and the changes can be
placed at will. Call a pair of neighboring letters that differ a \emph{change}. The patterns
are then the words in $+$ and $-$ with at most $k=d-1$ changes \cite[Section~4]{L}, and the
theorem has a form without geometry.

\begin{corollary}\label{cor:words}
Let $1\le k<n$. The words of length $n$ in two letters in which at most $k$ pairs of neighboring
letters differ can be listed cyclically, each once, with exactly one letter changed at each step,
if and only if $n$ or $k$ is odd.
\end{corollary}

\begin{observation}\label{obs:tour}
Figure~\ref{fig:tour} lists the $52$ words of length six with at most three changes as in
Corollary~\ref{cor:words}.
\end{observation}

\section{The construction}\label{sec:proof}

Let $T(n,k)$ be the set of words of length $n$ in $+$ and $-$ with at most $k$ changes. If $k<n$ and
both are even, then by Lawrence's theorem the numbers of its words with an even and with an odd
number of minus signs differ, while each step flips one sign, so there is no circuit.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.118in,y=0.118in]
\cell{1}{4}\cell{2}{3}\cell{2}{4}\cell{3}{2}\cell{3}{3}\cell{3}{4}\cell{4}{2}\cell{4}{3}%
\cell{5}{3}\cell{6}{3}\cell{6}{5}\cell{7}{2}\cell{7}{3}\cell{7}{5}\cell{8}{2}\cell{8}{5}%
\cell{9}{5}\cell{10}{4}\cell{10}{5}\cell{11}{2}\cell{11}{4}\cell{11}{5}\cell{12}{2}\cell{12}{3}%
\cell{12}{4}\cell{12}{5}\cell{13}{3}\cell{13}{4}\cell{13}{5}\cell{14}{0}\cell{14}{3}\cell{14}{4}%
\cell{14}{5}\cell{15}{0}\cell{15}{2}\cell{15}{3}\cell{15}{4}\cell{15}{5}\cell{16}{0}\cell{16}{2}%
\cell{16}{3}\cell{16}{4}\cell{17}{0}\cell{17}{2}\cell{17}{3}\cell{18}{0}\cell{18}{3}\cell{19}{0}%
\cell{19}{3}\cell{19}{4}\cell{20}{0}\cell{20}{4}\cell{21}{0}\cell{21}{4}\cell{21}{5}\cell{22}{0}%
\cell{22}{5}\cell{23}{0}\cell{24}{0}\cell{24}{2}\cell{25}{0}\cell{25}{1}\cell{25}{2}\cell{26}{0}%
\cell{26}{1}\cell{27}{0}\cell{27}{1}\cell{27}{3}\cell{28}{0}\cell{28}{1}\cell{28}{2}\cell{28}{3}%
\cell{29}{0}\cell{29}{1}\cell{29}{2}\cell{29}{3}\cell{29}{4}\cell{30}{0}\cell{30}{1}\cell{30}{3}%
\cell{30}{4}\cell{31}{0}\cell{31}{1}\cell{31}{4}\cell{32}{0}\cell{32}{1}\cell{32}{2}\cell{32}{4}%
\cell{33}{0}\cell{33}{1}\cell{33}{2}\cell{33}{4}\cell{33}{5}\cell{34}{0}\cell{34}{1}\cell{34}{4}%
\cell{34}{5}\cell{35}{0}\cell{35}{1}\cell{35}{5}\cell{36}{0}\cell{36}{1}\cell{36}{2}\cell{36}{5}%
\cell{37}{0}\cell{37}{1}\cell{37}{2}\cell{37}{3}\cell{37}{5}\cell{38}{0}\cell{38}{1}\cell{38}{2}%
\cell{38}{3}\cell{38}{4}\cell{38}{5}\cell{39}{0}\cell{39}{1}\cell{39}{3}\cell{39}{4}\cell{39}{5}%
\cell{40}{1}\cell{40}{3}\cell{40}{4}\cell{40}{5}\cell{41}{1}\cell{41}{2}\cell{41}{3}\cell{41}{4}%
\cell{41}{5}\cell{42}{1}\cell{42}{2}\cell{42}{3}\cell{42}{4}\cell{43}{1}\cell{43}{2}\cell{43}{3}%
\cell{44}{1}\cell{44}{2}\cell{44}{3}\cell{44}{5}\cell{45}{1}\cell{45}{2}\cell{45}{5}\cell{46}{1}%
\cell{46}{2}\cell{46}{4}\cell{46}{5}\cell{47}{1}\cell{47}{4}\cell{47}{5}\cell{48}{1}\cell{48}{5}%
\cell{49}{1}\cell{50}{1}\cell{50}{2}\cell{51}{2}
\draw[gray!70,very thin,step={(1,1)}] (0,0) grid (52,-6);
\end{tikzpicture}
\caption{Each column is a word, read from top to bottom, with black for~$-$; the list runs from left to right and returns to the start.}
\label{fig:tour}
\end{figure}

\paragraph{Odd length.} We pass from length $n$ to length $n+2$. Let $a$ be the first letter of a
word $v$ and $\bar a$ the other letter. Writing $aa$, $\bar aa$, $\bar a\bar a$ or $a\bar a$ in
front of $v$ adds $0$, $1$, $1$ or $2$ changes, so $T(n+2,k)$ splits into four rows, which are
copies of $T(n,k)$, $T(n,k-1)$, $T(n,k-1)$ and $T(n,k-2)$. Suppose circuits $H$, $K$ and $Q$ on
these three sets, or in some cases systems of disjoint cycles, are given. We follow $H$ in
the row $aa$ and $Q$ in the row $a\bar a$. This fails only at a \emph{first-letter step}, a step
$v\to v'$ that flips the first letter. The letter $a$ depends on the word, so the two letters in front
would have to flip too. There we make a detour through the two middle rows. With $a$ fixed as the first
letter of $v$, so that $v'$ begins with $\bar a$, the detours from $H$ and from $Q$ are
\[
aav\to aav'\to\cdots\to a\bar av'\to\bar a\bar av'
\qquad\text{and}\qquad
a\bar av\to\bar a\bar av\to\cdots\to\bar aav\to\bar aav'.
\]
Each arrow flips one letter. The word of $K$ at which a detour enters the middle rows, $v'$ from $H$ and
$v$ from $Q$, is its
\emph{start}. From its start the detour
follows $K$ in the row $\bar a\bar a$, forward if $k$ is odd and backward if $k$ is even.
It stops at the last word before the next start, crosses there to the row $\bar aa$, and goes back
along the same words. If every cycle of $K$ contains a start, the detours use up the two middle rows,
and one cycle is left from each cycle of $H$ and of $Q$. Two cycles that contain opposite sides of a
square (a $4$-cycle) of the graph are joined by exchanging these for the other two sides. Kemper and
Lawrence \cite[Theorem~5]{KL} already lengthened words by two letters to pass from the cube to the case
$d=n-1$.

To repeat this, we carry along four main properties.
\begin{enumerate}\setlength{\itemsep}{0pt}
\item[(i)] After a first-letter step on $T(n,j)$, $j\ge2$, the first two letters agree.
\item[(ii)] For even $j\ge2$ the cycles on $T(n,j)$ and on $T(n,j+1)$ have the same first-letter steps.
\item[(iii)] For $j\ge2$ the cycles on $T(n,j)$ contain the step between each constant word and the word
obtained by flipping its letter $n-3$. For $3\le j\le n-2$ they also contain this
step with the first letter flipped in both words. The directions depend only on $j$.
\item[(iv)] Every cycle of $K$ contains a start.
\end{enumerate}
By (i), at a first-letter step of $H$ the word $v'$ has one change fewer than $v$, so it lies on $K$, and
the first two letters agree at a start from $H$ and, for $k>3$, differ at one from $Q$. For $k=3$
we direct the circuit $Q$ on $T(n,1)$ so that its detours start at the two constant words, where none
from $H$ does. So no two detours have the same start. By (ii), the first-letter steps of $K$ are those of
$H$ if $k$ is odd and those of $Q$ if $k$ is even, and with the direction chosen above each of them ends
at a start. Hence no first letter is flipped along $K$ inside a detour. The steps in (iii) supply most
of the squares.

The cases $k=2$, $k=4$ and $k\ge n-1$ are treated separately. On $T(n,2)$ and, for $k\ge n-1$, on
the cube $T(n,k)$ the induction carries systems of disjoint cycles, and for $k=4$ and $k\ge n-1$
further squares join the cycles that result. The induction starts from lists written out for $n=5$, and the
circuits on $T(n,1)$, on $T(n,2)$ and on the cube that Corollary~\ref{cor:words} asks for are given
separately.

\paragraph{Even length.} Now $n$ is even and $k$ is odd. For $1<k<n-1$ take the circuits on $T(n-1,k)$ and
$T(n-1,k-1)$, and write $a$ in front of each word $v$ of the first and $\bar a$ in front of each
word of the second, where $a$ is again the first letter of $v$. By (ii) the two circuits have the same
first-letter steps. The two copies of such a step are not edges, since the letter in front would have to
flip too, but their ends form a square, and either pair of opposite sides can replace them. If
the two steps lie on different cycles, both choices join these, and if on one cycle, one choice keeps it
whole. After all replacements a single cycle is left. For $k=3$ the
system of cycles on $T(n-1,2)$ serves in place of a circuit. For $k=1$
the circuit is immediate, and for $k=n-1$ it is a cyclic Gray code of the cube.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main}, Corollary~\ref{cor:words} and Observation~\ref{obs:tour} are proved in
Lean~4 with Mathlib, from the definitions above and with no other theorem assumed. In particular, Lean
proves again when the invariant, determined in \cite{L}, is zero. The axioms used are
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, the standard ones of Lean.

In the
\href{https://github.com/6/clank-lab/tree/alternating-arrangement-tour-v1/results/alternating-arrangement-tour}{code}
file \texttt{Challenge.lean}, a sign vector is a function \texttt{x} from $\{1,\dots,n\}$ to the
truth values, with \texttt{true} for minus, and
\begin{itemize}\setlength{\itemsep}{0pt}
\item \texttt{IsTope $\alpha$ d x} says that some $c\in\R^d$ has
$\sum_{j<d}c_j\alpha_i^{\,j}<0$ where \texttt{x} is minus and $>0$ elsewhere;
\item \texttt{signGraph P} is the graph on the sign vectors with property \texttt{P}, two being
adjacent when they differ in exactly one place;
\item \texttt{oddEven P} is the difference, in absolute value, between the numbers of these vectors with
an even and with an odd number of minus signs.
\end{itemize}
These are the sign vectors, the tope graph and the invariant of the introduction. Regions and facets
do not appear in Lean. Theorem~\ref{thm:main} is
\begin{quote}\ttfamily\small\frenchspacing
theorem circuit \{n d : $\mathbb N$\} (hn : 2 $\le$ n) (hd : 2 $\le$ d)\\
\hspace*{3em}\{$\alpha$ : Fin n $\to$ $\R$\} (mono : StrictMono $\alpha$) :\\
\hspace*{2em}((signGraph (IsTope $\alpha$ d)).IsHamiltonian $\leftrightarrow$ oddEven (IsTope $\alpha$ d)
= 0) $\wedge$\\
\hspace*{3em}(oddEven (IsTope $\alpha$ d) = 0 $\leftrightarrow$ n < d $\vee$ Odd n $\vee$ Even d)
\end{quote}
Here \texttt{IsHamiltonian} is Mathlib's notion: for more than one vertex, some cycle visits every
vertex exactly once. Corollary~\ref{cor:words} is \texttt{words}, stated for
length $n+1$, and Observation~\ref{obs:tour} is \texttt{figure\_tour}.

Kemper and Lawrence \cite[Section~2]{KL} take the regions as vertices, two being adjacent when they share
a facet. For $d\ge2$ this is the graph on sign vectors, as in \cite[Definitions~2.9 and~2.10]{KSSW}: the
$H_i$ are distinct, so only one of them separates two regions that share a facet, and if two vectors differ
only at $i$, a segment between the regions meets $H_i$ alone, so they share a facet. Counting plus signs
instead, as \cite{KL} and \cite{L} do, gives the same $\inv$, since the two signed counts differ by the
factor $(-1)^n$.

The construction, its formalization and the text were produced by models from Anthropic. Some
definitions and one lemma come from an earlier formalization by a model from OpenAI.


\begin{thebibliography}{9}

\bibitem{KL}
Y. Kemper and J. Lawrence,
\href{https://doi.org/10.1016/j.ejc.2017.10.002}{The odd-even invariant and Hamiltonian circuits
in tope graphs}, \emph{European J. Combin.} \textbf{69} (2018), 76--90.
\href{https://arxiv.org/abs/1610.05039}{arXiv:1610.05039}.

\bibitem{KSSW}
V. K\"orber, T. Schnieders, J. Stricker and J. Walizadeh, Hamiltonian cycles in simplicial and
supersolvable hyperplane arrangements, preprint (2025), version~3 (April 9, 2026),
\href{https://arxiv.org/abs/2508.14538v3}{arXiv:2508.14538v3}.

\bibitem{L}
J. Lawrence,
\href{https://doi.org/10.1016/j.ejc.2005.05.006}{The odd-even invariant of an oriented matroid},
\emph{European J. Combin.} \textbf{27} (2006), 806--813.

\end{thebibliography}
\end{document}